\documentclass[10pt,twocolumn]{article}
\usepackage[letterpaper,margin=0.72in,columnsep=0.25in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,booktabs,array,tabularx,graphicx}
\IfFileExists{newtxtext.sty}{\usepackage{newtxtext,newtxmath}}{\usepackage{txfonts}}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\usepackage{cleveref}
\hypersetup{pdftitle={Recovering marked circles and spheres from scalar Brownian observations},pdfauthor={Mark Gladden},pdfsubject={C111; retained findings through DRE14}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\Law}{\operatorname{Law}}

\newcommand{\dist}{\operatorname{dist}}

\newcommand{\W}{\mathsf W}
\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\ip}[2]{\langle#1,#2\rangle}
\newcommand{\ind}{\mathbf 1}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\sphere}{\mathbb S^2}
\newcommand{\OO}{\mathrm O}
\newcommand{\Res}{\mathcal R}
\newcommand{\Gap}{\mathcal G}
\newcommand{\Aop}{\mathcal A}
\newcommand{\Q}{\mathcal Q}
\title{Recovering marked circles and spheres from scalar Brownian observations:\\finite-moment certificates and one-lag rigidity}
\author{Mark Gladden\\\small EQP AI, independent research laboratory\\\small\href{https://eqp.ai}{eqp.ai}}
\date{6 November 2026}
\begin{document}
\twocolumn[\maketitle
\begin{abstract}
A scalar observation of stationary Brownian motion can identify a marked geometric model only relative to a specified class of hidden spaces. We establish two such results. On a circle of unknown radius, five covariances through four positive lags certify exactly two occupied Fourier frequencies among all continuous circle sensors. When the frequencies are in ratio $1:2$, the mean and third centered moment complete the identification of a primitive marked circle; every other circle realization is a positive-integer cover with the same scalar path law. The certificate also bounds spectral leakage. A phase-warped example shows that convergence of complete finite-horizon scalar path laws need not yield physical two-frequency approximation or convergence of radii. On round two-spheres, one complete pair law identifies radius and sensor up to one orthogonal transformation. The reference has a unique peak, concentric top excursion caps, and symmetric decreasing longitude profiles about a common meridian; the competitor is only assumed continuous and uniquely peaked on another round two-sphere. The proof recovers latitude value laws by analytic continuation of heat transforms and aligns them by classical strict rearrangement. A smooth example has disconnected lower excursions. These are exact population identification results, with separate conditional approximation bounds, not finite-sample reconstruction guarantees.
\end{abstract}
\vspace{0.8em}]
\section{Introduction}
An unknown sensor $h$ converts a spatial Brownian motion $X_t$ into a scalar process $Y_t=h(X_t)$. What does its law determine about the metric and the sensor together? Even an entire scalar path law need not reveal the physical space: pulling a sensor back to a larger covering circle preserves that law. The relevant inverse problem must specify both its observation and its class of competing marked spaces.

This paper gives two answers with deliberately different data requirements.
\textbf{Circle identification} (Theorems~\ref{thm:certificate}--\ref{thm:seven}) starts with seven exact population quantities: a mean, five covariances, and a third centered moment. When the positive-moment certificate has zero residual and positive leading determinant, it reduces every continuous circle competitor to two occupied frequencies. In exact ratio $1:2$, these data determine the primitive radius and sensor up to rotation and reflection, while the integer covering degree remains invisible.
\textbf{Sphere identification} (Theorem~\ref{thm:sphere}) instead uses one \emph{complete} two-time law. A reference with a unique peak, concentric top caps, and a common-meridian ordering is determined, together with its radius, among all continuous uniquely peaked sensors on round two-spheres. No cap or meridian assumption is imposed on the competitor.

Both results combine classical tools with the constraints of the Brownian observation model. On circles, covariances are moments of a positive measure on heat eigenvalues. The vanishing-square support principle belongs to classical truncated-moment theory; see Curto--Fialkow~\cite[Lemma~3.7 and Theorems~3.9--3.10]{curtofialkow}. Prony reconstruction supplies the familiar annihilating-polynomial viewpoint~\cite{kunis}. Positivity, rather than a sparsity assumption on the competitor, makes the support conclusion possible. The subsequent contribution is the marked-circle classification, including its exact covering ambiguity. Higher moments recover relative harmonic phase, as in the classical phase-coupling and bispectrum literature~\cite{elgar,bendory}; Appendix~\ref{app:phase} identifies the first phase-bearing polynomial degree for each coprime frequency pair.

On spheres, rare top events first determine the radius and align the top caps. Mixed scalar cap tests then determine the value law on every latitude by analytic continuation. These laws alone do not align the longitudes. The remaining heat-product observation and strict rearrangement equality supply one common shift. The analytic inputs are strict rearrangement~\cite[Theorem~2]{burchard}, its periodic form and common-shift argument~\cite[Theorem~3.2 and proof of Theorem~1.2]{cabre}, and heat-kernel monotonicity~\cite{alonso}. The constant-profile exception is essential.

The closest observation-model comparison is scenery reconstruction. Gross~\cite{gross} reconstructs indicator sceneries on a known torus from an entire trace under spectral conditions on the motion; the symmetric one-dimensional case permits reflection. Here the radius is unknown and the data are either finitely many population numbers or one complete pair law. A complete law contains infinitely many scalar tests; a finite moment vector does not. These are not interchangeable experiments.

Sections~\ref{sec:circle} and~\ref{sec:sphere} prove the two exact identification results. Section~\ref{sec:quantitative} develops conditional circle approximation and a full-path instability example; Section~\ref{sec:twists} explains why the heat product resolves latitude-dependent twists and gives a conditional bound. Table~\ref{tab:scope} states the distinct data requirements. Longer calculations are in the appendices; Section~\ref{sec:formal} separates analytic proof from the accepted formal coverage.

\section{Observation model and equivalence}\label{sec:model}
Brownian motion is stationary with respect to normalized Riemannian volume, and its generator is $\Delta/2$, with nonpositive Laplacian. The physical lag $\tau>0$ is known and shared by all models being compared. The unknown sensor is real and continuous unless stronger regularity is stated. A \emph{marked} isometry preserves both the metric and the sensor. Sensor equality is always allowed one common spatial isometry, not independent phase adjustments for different harmonics or latitudes.

The common link between the data and geometry is the heat semigroup $T_t$. Conditional expectation and stationarity give
\begin{equation}\label{eq:observation_identity}
 \E[\psi(Y_0)\chi(Y_t)]
 =\ip{\psi\circ h}{T_t(\chi\circ h)}_{L^2(\mu)}
\end{equation}
for bounded scalar tests $\psi,\chi$. Circle covariances use linear tests; the sphere proof also uses threshold and polynomial tests. The observation supplies these tested matrix elements, not the full heat operator on arbitrary spatial functions.

On the circle $C_R$ with metric $R^2\dd\theta^2$, normalized angular measure is $\dd\theta/(2\pi)$ and
\begin{equation}\label{eq:circle_generator}
 L_R=\frac{1}{2R^2}\partial_\theta^2,
 \qquad Y_t=h(\Theta+W_t/R),
\end{equation}
where $\Theta$ is uniform modulo $2\pi$ and independent of a standard real Brownian motion $W$. Periodicity is understood in the argument of $h$.

A marked circle is \emph{primitive} here if its sensor has no nontrivial rotational period. For a finite Fourier sensor this means that the occupied frequencies have greatest common divisor one. Primitivity refers only to the circle-covering classification; it is not a claim of minimality among all hidden-state representations.

On the round sphere $S_R^2$, we use unit-vector coordinates $\xi\in\sphere$, normalized area $\mu$, and generator $(2R^2)^{-1}\Delta_{\sphere}$. The pair datum is
\begin{equation}\label{eq:pairdatum}
 P_{R,h}^{\tau}=\Law\bigl(h(X_0),h(X_\tau)\bigr).
\end{equation}
Equality of this probability measure means equality of every bounded scalar endpoint test. It is not equality of only a covariance, a finite threshold table, or a single sampled pair. An equality theorem for \eqref{eq:pairdatum} does not by itself provide a stable inverse from empirical observations.

We use $\norm{\cdot}_2$ for the spatial $L^2$ norm under normalized volume. For a metric $d$, $\W_{2,d}$ is quadratic Wasserstein distance with cost $d^2$. On $\R^k$ we distinguish Euclidean distance from
\begin{equation}\label{eq:rmsmetric}
 d_k(y,y')=\left(k^{-1}\sum_{i=1}^k|y_i-y_i'|^2\right)^{1/2}.
\end{equation}
The path-space metric, when used, is the supremum norm on a specified finite time interval.

\begin{table*}[t]
\caption{Observation requirements and conclusions. The clock is known and Brownian motion is stationary. Exact data are population quantities, not finite samples. U/P/M are the reference hypotheses in Section~\ref{sec:sphere}. Formal coverage is separate (Section~\ref{sec:formal}).}\label{tab:scope}
\small
\begin{tabularx}{\textwidth}{@{}p{0.17\textwidth}p{0.24\textwidth}p{0.28\textwidth}X@{}}
\toprule
Result & Observation & Required class or margins & Identified object or bound\\
\midrule
Circle classification (Theorem~\ref{thm:seven}) & $\mu_h,K_0,\ldots,K_4,S$: seven exact numbers & Continuous circle sensors on both sides; zero residual, two distinct roots with \mbox{$b=a^4$} & Primitive marked circle; physical radius remains an integer multiple\\[4pt]
Leakage and projection (Proposition~\ref{prop:leakage}) & Five covariances, with optional simultaneous error bounds & Circle model; known physical geometry and selected eigenvalues for the projection bound & Spectral leakage; $L^2$ and finite-observation $\W_2$ bounds\\[4pt]
Approximate resonant factor (Appendix~\ref{app:robust}) & $\mu_h,K_0,\ldots,K_4,S,M_6$: eight quantities and simultaneous errors & Radius and sensor bounds; isolated windows, positive powers, ratio window and strict moment-gap test & Selected modes are exactly $1:2$; the full sensor may retain a nonzero tail\\[4pt]
Sphere rigidity (Theorem~\ref{thm:sphere}) & One complete exact pair law & Round $S^2$ on both sides; reference U/P/M; competitor continuous with unique maximum & Radius and sensor up to one $\OO(3)$ transformation\\[4pt]
Twist alignment (Proposition~\ref{prop:twist_stability}) & Known latitude profiles and heat-product deficit & First-longitude-harmonic twist class; interior support and positive kernel margin & $L^2$ error after one axial shift; not an arbitrary-sensor noisy inverse\\
\bottomrule
\end{tabularx}
\end{table*}

\begin{figure*}[t]
\centering\includegraphics[width=0.97\textwidth]{figures/identification_routes.pdf}
\caption{Two proof routes, not two equivalent observation protocols. The sphere route uses a complete pair law and reference U/P/M. Analytic continuation recovers latitude value laws but not their orientation; heat-product equality supplies the final alignment. See Table~\ref{tab:scope} for the complete assumptions.}\label{fig:routes}
\end{figure*}
\section{Finite certification of a marked circle}\label{sec:circle}
Write $\mu_h=\E Y_0$, $f=h-\mu_h$, and
\begin{equation}\label{eq:circle_data}
 K_j=\E[f(X_0)f(X_{j\tau})]\quad(0\le j\le4),
 \qquad S=\E f(X_0)^3.
\end{equation}
For the real Fourier coefficients of $f$, put
\begin{equation}\label{eq:positive_moments}
 \begin{aligned}
 w_n&=\tfrac12(a_n^2+b_n^2),&
 \lambda_n&=e^{-\tau n^2/(2R^2)},\\
 K_j&=\sum_{n\ge1}w_n\lambda_n^j.
 \end{aligned}
\end{equation}
The covariance identity follows from the heat multiplier and Parseval. All sums converge absolutely, including $j=0$, because $\sum w_n=\norm f_2^2$. Thus no finite Fourier-degree premise has been introduced. An \emph{occupied frequency} is an $n\ge1$ with $w_n>0$; two occupied frequencies need not be frequencies one and two.

\subsection{A positive-moment support test}
\begin{theorem}[Exact two-frequency certificate]\label{thm:certificate}
For a continuous circle sensor, suppose
\begin{equation}\label{eq:delta}
 \Delta_K=K_0K_2-K_1^2>0.
\end{equation}
Define
\begin{equation}\label{eq:annihilator}
 \begin{aligned}
 \alpha&=\frac{K_0K_3-K_1K_2}{\Delta_K},&
 \beta&=\frac{K_1K_3-K_2^2}{\Delta_K},\\
 p(x)&=x^2-\alpha x+\beta,&
 \Res&=K_4-\alpha K_3+\beta K_2.
 \end{aligned}
\end{equation}
Then
\begin{equation}\label{eq:positive_residual}
 \Res=\sum_{n\ge1}w_np(\lambda_n)^2
 =\frac{\det(K_{i+j})_{i,j=0}^2}{\Delta_K}\ge0.
\end{equation}
Moreover, $\Res=0$ if and only if exactly two positive Fourier frequencies are occupied. In that case $p$ has distinct roots $0<b<a<1$, the occupied heat factors, and their positive weights are
\begin{equation}\label{eq:weights}
 w_a=\frac{K_1-bK_0}{a-b},\qquad
 w_b=\frac{aK_0-K_1}{a-b}.
\end{equation}
The sensor is pointwise equal to its two-frequency Fourier polynomial plus its mean.
\end{theorem}
\begin{proof}
Let $\nu=\sum_{n\ge1}w_n\delta_{\lambda_n}$. Equations~\eqref{eq:annihilator} solve
\[
 \int p\dd\nu=0,\qquad \int xp\dd\nu=0.
\]
Consequently $\int p^2\dd\nu=\int x^2p\dd\nu=\Res$. The determinant identity is the Schur complement of the leading $2\times2$ moment matrix. If $\Res=0$, every occupied heat factor is a root of $p$, since every term in the sum is nonnegative. The positive determinant $\Delta_K$ excludes support on zero or one point. The heat factors decrease strictly with $n$, so exactly two frequencies remain. Conversely, the monic polynomial vanishing at two occupied factors satisfies the two normal equations and has zero residual. Solving the first two moment equations gives \eqref{eq:weights}. The $L^2$ Fourier reconstruction is a finite polynomial; continuity makes its equality with the original sensor pointwise.
\end{proof}
The certificate is the two-atom instance of the classical positive truncated-moment support principle~\cite[Lemma~3.7 and Theorems~3.9--3.10]{curtofialkow}, written in observable covariance coordinates. Its role here is to certify support among \emph{all continuous circle competitors} before using a finite-dimensional inverse. If $K_0=0$, the sensor is constant and no radius is identified. If $K_0>0$ and $\Delta_K=0$, the same variance argument gives one occupied frequency, again with an integer-cover ambiguity.

\subsection{Seven numbers and the invisible covering degree}
\begin{theorem}[Primitive marked-circle classification]\label{thm:seven}
Suppose the exact data \eqref{eq:circle_data} satisfy the hypotheses and zero-residual conclusion of Theorem~\ref{thm:certificate}, and their ordered roots satisfy $b=a^4$. Set
\begin{equation}\label{eq:canonical_inverse}
 \begin{gathered}
 R_* =\sqrt{\frac{-\tau}{2\log a}},\qquad
 A=\sqrt{2w_a},\qquad D=\sqrt{2w_b},\\
 B=\frac{4S}{3A^2},\qquad C=\sqrt{D^2-B^2},\\
 h_*(\varphi)=\mu_h+A\cos\varphi+B\cos2\varphi+C\sin2\varphi.
 \end{gathered}
\end{equation}
For actual circle data the radicand is nonnegative, $A,D>0$, and $C\ge0$. Every continuous circle realization of the same seven numbers has, for some $n\in\N_{>0}$, radius $R=nR_*$ and a sensor equal to the pullback of $h_*$ under an $n$-fold covering after one common rotation or reflection. Conversely, every such cover has the same entire stationary scalar path law as $(C_{R_*},h_*)$.
\end{theorem}
\begin{figure*}[t]
\centering
\includegraphics[width=.475\textwidth]{figures/cover_sensors.pdf}\hfill
\includegraphics[width=.475\textwidth]{figures/cover_covariances.pdf}
\caption{The same scalar process on different physical circles. Let $R_*=1$, $\tau=1$, and $h_*(\varphi)=\cos\varphi+0.4\cos2\varphi+0.25\sin2\varphi$. Left: $h_m(\theta)=h_*(m\theta)$ on radii $R=mR_*$, for $m=1,2,3$. Right: their common exact covariance $K_j=\tfrac12e^{-j/2}+\tfrac{0.4^2+0.25^2}{2}e^{-2j}$ and its two contributions. Theorem~\ref{thm:seven} proves equality of the entire scalar path laws, not only the plotted covariances. These curves are formula evaluations, not sampled data.}\label{fig:covers}
\end{figure*}
\begin{proof}
Let the occupied physical frequencies be $n<m$. The equality $b=a^4$ gives $m^2=4n^2$, hence $m=2n$ and $R=nR_*$. After replacing the angle by $\varphi=n\theta$, rotate to make the first harmonic $A\cos\varphi$, with $A>0$. Write the second as $B\cos2\varphi+C\sin2\varphi$. Reflection leaves the first harmonic fixed and allows $C\ge0$. Orthogonality gives $B^2+C^2=2w_b$ and
\begin{equation}\label{eq:skew}
 S=\frac34 A^2B.
\end{equation}
In particular, zero skew gives $B=0$ and $C=D$ in this gauge; it does not leave the phase arbitrary. This proves all inverse formulas and their feasibility. It also proves uniqueness of the primitive sensor up to one $\OO(2)$ action, including $S=0$ and $C=0$.

For the converse, write the covering process as $h_*(n\Theta+nW_t/(nR_*))$. The angle $n\Theta$ modulo $2\pi$ is uniform and independent of $W$, so this is exactly the primitive stationary scalar process in law. Rotations and reflections preserve Brownian law. This gives every finite-dimensional law and, for continuous versions, the continuous path law.
\end{proof}
The data are the mean, five covariances including variance, and the third centered marginal moment: seven \emph{population} numbers, using the four positive lags $\tau,2\tau,3\tau,4\tau$. They are not seven independent observations. Nor do they identify $n$. A separate assumption excluding nontrivial rotational periods, such as a unique global maximum, would force $n=1$ in the exact two-frequency setting. That assumption is not itself certified by these numbers.

Figure~\ref{fig:covers} illustrates why a change in physical angular frequency can be invisible after the radius changes with it.

For general occupied frequencies $n=dr$, $m=ds$, with $r<s$ coprime, the roots determine $s/r=\sqrt{\log b/\log a}$ and the primitive radius $R/d$. A centered moment of degree $r+s$ then determines the phase orbit. Every polynomial time moment of smaller total degree is phase-blind. Appendix~\ref{app:phase} gives the formulas and the frequency-balance proof. This is an exact arithmetic statement; approximate heat factors do not justify rounding a logarithmic ratio to an exact rational number.

\subsection{Why a good moment fit is not model validation}\label{sec:aliases}
A lower-dimensional inverse is useful only within its stated class. Appendix~\ref{app:chart} gives a six-feature chart for a sensor already known to have frequencies one and two; it remains valid at zero skew. The following exact alias shows why it cannot replace Theorem~\ref{thm:certificate}.

On radius one, take $\tau=2\log2$ and $h(\theta)=\cos2\theta+\cos3\theta$. Its six features
\[
 (\mu_h,V,S,K,M_4,J_{31})
 =\left(0,1,0,\frac{33}{1024},\frac94,\frac{297}{4096}\right)
\]
coincide with those of $h_*(\theta)=\cos\theta+\sin2\theta$ at the radius corresponding to the unique $q\in(0,1)$ satisfying $q+q^4=33/512$. Here $V=K_0$, $K=K_1$, $M_4=\E f(X_0)^4$, and $J_{31}=\E[f(X_0)^3f(X_\tau)]$. The radii differ. Their lag-two covariances differ by
\[
 \frac{1}{16\cdot512}-q^5>0.
\]
Thus the equality is only of the displayed features, not of the pair laws.

Even the seven-number circle certificate does not infer that the hidden space is a circle. On the product of independent circles of radii $R$ and $R/2$, the sensor $\cos\theta+\cos\phi$ has the same mean, all covariances, and third moment as $\cos\theta+\sin2\theta$ on $C_R$. The fourth and $J_{31}$ moments also agree. Their sixth marginal moments are respectively $25/4$ and $185/32$. This is a finite-feature alias across geometric classes, not a counterexample to Theorem~\ref{thm:seven}, which assumes a circle on both sides.

\section{One-lag rigidity on a round two-sphere}\label{sec:sphere}
We now change both the geometry and the data: the input is the complete pair law \eqref{eq:pairdatum}, not the seven circle statistics. The following reference assumptions permit nonzonal sensors and disconnected lower excursions, but are strong structural restrictions.

\subsection{Reference hypotheses and main theorem}
Choose a pole $p\in\sphere$ and perpendicular unit vectors $e,e_2$. In latitude--longitude coordinates,
\begin{equation}\label{eq:latitude}
 \begin{aligned}
 \xi(z,\varphi)&=zp+\sqrt{1-z^2}
                    (\cos\varphi\,e+\sin\varphi\,e_2),\\
 \dd\mu&=\frac{\dd z}{2}\frac{\dd\varphi}{2\pi}.
 \end{aligned}
\end{equation}
The reference $h\in C(\sphere)$ satisfies:

\noindent\textbf{U (unique peak).} Its maximum $H$ is attained only at $p$.

\noindent\textbf{P (concentric top caps).} After restricting to sufficiently high thresholds, there are $u_0<H$, $-1<c_0<1$, and a continuous strictly increasing bijection $c:(u_0,H)\to(c_0,1)$ such that
\begin{equation}\label{eq:top_caps}
 \{h>u\}=\{\xi:\xi\cdot p>c(u)\}
 \quad (u_0<u<H).
\end{equation}

\noindent\textbf{M (common-meridian order).} At every $-1<z<1$, the periodic profile $\varphi\mapsto h(\xi(z,\varphi))$ is even and nonincreasing on $[0,\pi]$, about the same chosen meridian. Constant profiles and plateaus are allowed. No monotonicity in $z$ is assumed.

\begin{theorem}[Marked-sphere rigidity]\label{thm:sphere}
Let $h$ satisfy U, P, and M on $S_R^2$. Let $k$ be any continuous sensor with a unique global maximum on another round sphere $S_{\widetilde R}^2$. If
\[
 P_{R,h}^{\tau}=P_{\widetilde R,k}^{\tau},
\]
then $R=\widetilde R$ and there is one $O\in\OO(3)$ such that
\begin{equation}\label{eq:sphere_conclusion}
 k(O\xi)=h(\xi)\qquad(\xi\in\sphere).
\end{equation}
Conversely, this relation gives equality of the entire stationary continuous scalar path laws.
\end{theorem}
The proof has four steps. Unique peaks determine the radius; P and spherical rearrangement align the top caps; mixed cap tests and analytic continuation determine latitude value laws; M and one heat-product equality align all nonconstant latitudes. Only the last step uses M. Sections~\ref{sec:pole}--\ref{sec:common_shift} carry out these steps.

The competitor is not assumed to satisfy P or M. Both geometries, however, are assumed round two-spheres. A unique peak does not certify roundness of an unknown surface. The reference class is not asserted to be generic. Indeed, M imposes a reflection symmetry; and a nonzonal real-analytic sensor cannot be exactly axial on an open top region, so the nonzonal smooth example below is deliberately nonanalytic.

\subsection{Classical inputs and normalization}
Set $s=\tau/(2R^2)$. Relative to normalized area, the heat kernel is
\begin{equation}\label{eq:sphere_kernel}
 q_s(\xi\cdot\eta)=\sum_{\ell=0}^{\infty}(2\ell+1)
           e^{-s\ell(\ell+1)}P_\ell(\xi\cdot\eta),
\end{equation}
where $P_\ell(1)=1$. Thus the time-$\tau$ heat operator $T=T_\tau$ acts by integration against $q_s\dd\mu$. In particular, $T1=1$ and the coordinate covariance is $e^{-2s}/3$, not $e^{-s}/3$. Appendix~\ref{app:normalization} records the longitude-average identity and tail convention used throughout.

For $s>0$, $q_s$ is positive and strictly increasing in its inner-product argument on $(-1,1)$. The radial monotonicity theorem of Alonso-Or\'an et al.~\cite[Theorem~1.1]{alonso} gives monotonicity in geodesic distance. Strict order also follows from that monotonicity, analyticity of \eqref{eq:sphere_kernel}, and its nonzero degree-one coefficient: equality at two distinct arguments would give a constant interval and then a constant analytic kernel.

We use two consequences of classical rearrangement. For a positive strictly radially decreasing kernel on a sphere, sets of given nontrivial masses maximize their interaction when they are caps with a common center; equality forces that configuration up to one isometry and null sets. For a positive even kernel on the circle, strictly decreasing on $(0,\pi)$, the interaction of nonnegative profiles is maximized by their symmetric decreasing rearrangements. If both profiles are nonconstant and the interaction is finite, equality forces a common translate of both rearrangements. If either profile is constant, equality gives no alignment information. These are applications of Burchard--Hajaiej~\cite[Theorem~2]{burchard}; for the exact periodic statement and its attribution to earlier rearrangement inequalities, see Cabr\'e--Csat\'o--Mas~\cite[Theorem~3.2]{cabre}. All functions used below are bounded, so the finiteness hypotheses hold.

\subsection{Steps 1--2: radius and top-cap alignment}\label{sec:pole}
First recover the radius, before comparing cap extremizers across models. For a continuous uniquely peaked sensor, compactness implies that the sets $E_\delta=\{h>H-\delta\}$ shrink to the maximizing point. Their masses are positive. Continuity of the kernel gives
\begin{equation}\label{eq:peak_ratio}
 \frac{\Prob(Y_0>H-\delta,Y_\tau>H-\delta)}
      {\Prob(Y_0>H-\delta)^2}
 \longrightarrow q_s(1).
\end{equation}
The endpoint $H$ is the upper support endpoint of the scalar marginal. At fixed $\tau$, the series
\[
 q_s(1)=\sum_{\ell\ge0}(2\ell+1)
       e^{-\tau\ell(\ell+1)/(2R^2)}
\]
is strictly increasing in $R$. Equal pair laws and unique maxima therefore give $R=\widetilde R$ without any prior spatial alignment.

For a top threshold $u$, its mass determines the reference height:
\begin{equation}\label{eq:cap_height}
 c(u)=1-2\Prob(Y_0>u).
\end{equation}
The reference top set is a cap, hence maximizes its self heat content at that mass. Pair-law equality and strict spherical rearrangement force $\{k>u\}$ to be a cap modulo a null set. Mixed high-threshold probabilities equal those of the concentric reference caps, so their equality case makes the competitor centers common. One may first take a countable dense family of top thresholds, obtaining a single full-measure set for all indicators. One spatial rotation then aligns its common center with $p$. The pair identities used below extend from this family to every top-cap height by dominated convergence; continuity of $c(u)$ in \eqref{eq:cap_height} makes the shared scalar marginal atom-free at every top threshold, and cap boundaries have zero area. No latitude coordinate has been observed or supplied externally.

\subsection{Step 3: the value law on each latitude}
For a function $v$ on the sphere, let
\[
 (\Aop v)(z)=\frac1{2\pi}\int_0^{2\pi}v(\xi(z,\varphi))\dd\varphi
\]
be its average over rotations around $p$. This averaging commutes with $T$.

\begin{lemma}[Latitude value laws]\label{lem:latitude}
After the radius and top-cap alignment above, equality of pair laws implies, for every $z\in[-1,1]$,
\begin{equation}\label{eq:latitude_laws}
 \Law_{\varphi\sim\mathrm{Unif}}\bigl(k(\xi(z,\varphi))\bigr)
 =\Law_{\varphi\sim\mathrm{Unif}}\bigl(h(\xi(z,\varphi))\bigr).
\end{equation}
Only U and P are needed on the reference for this lemma.
\end{lemma}
\begin{proof}
Fix a real polynomial $\psi$ and put $v=\psi(k)-\psi(h)$. The sensors have a common compact range, so this is a bounded scalar test on their values. The observation identity \eqref{eq:observation_identity}, applied to a top event at the first endpoint, gives
\begin{equation}\label{eq:zero_caps}
 0=\ip{\ind_{\{z>c\}}}{Tv}
  =\frac12\int_c^1(T\Aop v)(z)\dd z,
 \qquad c_0<c<1.
\end{equation}
Differentiating shows that $F=T\Aop v$ vanishes on $(c_0,1)$. If
\[
 v_\ell=\frac12\int_{-1}^1(\Aop v)(z)P_\ell(z)\dd z,
\]
then
\begin{equation}\label{eq:latitude_series}
 F(z)=\sum_{\ell\ge0}(2\ell+1)e^{-s\ell(\ell+1)}
                         v_\ell P_\ell(z).
\end{equation}
Legendre orthogonality gives $|v_\ell|\le\norm{\Aop v}_2/\sqrt{2\ell+1}$. On every compact complex disk, $P_\ell$ grows at most exponentially in $\ell$, whereas the heat weight decays quadratically exponentially. Thus \eqref{eq:latitude_series} is entire in $z$. The identity theorem makes $F$ identically zero. Every heat eigenvalue is nonzero, so $\Aop v=0$ in $L^2([-1,1],\dd z/2)$.

Continuity of both sensors makes $\Aop v$ continuous, including at the poles. Hence it vanishes at every latitude. Applying this to each monomial gives equality of all moments of the two latitude laws. Their common bounded support makes polynomials dense in the continuous test functions, proving \eqref{eq:latitude_laws}.
\end{proof}
The analytic continuation is a uniqueness argument. It supplies neither a bounded backward-heat inverse nor a noise-stable procedure for recovering latitude laws from approximate cap observations.

\subsection{Step 4: one longitude shift}\label{sec:common_shift}
\begin{proof}[Proof of Theorem~\ref{thm:sphere}]
Work after the radius and pole alignment. Add a common constant $C_0$ so that both sensors are nonnegative. Their marginal means agree, and $T1=1$, so equality of the observed raw product is equivalent to
\begin{equation}\label{eq:energy_equality}
 \Q(k+C_0)=\Q(h+C_0),\qquad \Q(v)=\ip v{Tv}.
\end{equation}
Write $h_z(\varphi)=h(\xi(z,\varphi))$ and similarly for $k_z$. For each latitude $z$, Lemma~\ref{lem:latitude} gives equimeasurability; M says that $h_z+C_0$ is the symmetric decreasing rearrangement of $k_z+C_0$. For interior $z,w$, the longitude interaction kernel is
\begin{equation}\label{eq:longitude_kernel}
 \kappa_{z,w}(\psi)=q_s\bigl(zw+\sqrt{1-z^2}\sqrt{1-w^2}\cos\psi\bigr).
\end{equation}
It is positive, even, and strictly decreasing for $0<\psi<\pi$. The periodic rearrangement inequality therefore gives a nonnegative interaction deficit for every such pair. Integrating these deficits against $\dd z\dd w/4$ gives $\Q(h+C_0)-\Q(k+C_0)$, which is zero by \eqref{eq:energy_equality}. Equality consequently holds for almost every latitude pair.

Let $J$ be the set of nonconstant reference latitude profiles. For $z\notin J$, \eqref{eq:latitude_laws} is a point mass and already makes $k_z=h_z$. If $J$ has measure zero, equality of the two sensors follows almost everywhere and then everywhere by continuity. Otherwise Fubini selects one $z_*\in J$ for which strict equality applies with almost every $w\in J$. The equality theorem says that $k_{z_*}$ and $k_w$ are common translates of $h_{z_*}$ and $h_w$.

A nonconstant continuous symmetric decreasing circle profile has no nontrivial rotational stabilizer: some proper superlevel set is a centered arc of strictly intermediate length, with a unique center. Thus the translate chosen for $z_*$ is unique modulo $2\pi$, and the same translate works for almost every nonconstant latitude. Constant latitudes require no choice. After this one axial rotation, $k=h$ almost everywhere on the sphere. Continuity and full-support area upgrade the equality to every point. Composing with the earlier pole alignment gives \eqref{eq:sphere_conclusion}. Isometry invariance of stationary Brownian motion proves the converse.
\end{proof}
The passage from pairwise equality to a common shift follows the slice-alignment logic used by Cabr\'e, Csat\'o, and Mas~\cite[proof of Theorem~1.2]{cabre}. It is essential to keep the constant-profile exception rather than assigning a spurious orientation to every latitude.

The proof uses less than arbitrary endpoint tests once its structure is known: the scalar marginal and peak ratio, all high--high event probabilities, all mixed top-event/polynomial tests, and one raw heat-product moment suffice. This is still an infinite collection of exact population observations at one lag, not a finite-statistic theorem.

\section{What a small residual does and does not imply}\label{sec:quantitative}
Exact support certification is discontinuous at zero. Its quantitative counterpart is a leakage bound, not a declaration that a small positive residual vanishes.

\subsection{Leakage and known-geometry approximation}
For proposed roots $0<b<a<1$, define
\begin{equation}\label{eq:proposed_residual}
 \Res(a,b)=\sum_{n\ge1}w_n(\lambda_n-a)^2(\lambda_n-b)^2
          =\sum_{j=0}^4 c_jK_j,
\end{equation}
where the coefficients, in increasing order, are
\begin{equation}\label{eq:residual_coefficients}
 \begin{aligned}
 (c_0,\ldots,c_4)=\bigl(&a^2b^2,-2ab(a+b),\\
 &(a+b)^2+2ab,-2(a+b),1\bigr).
 \end{aligned}
\end{equation}
When $a,b$ are the roots in Theorem~\ref{thm:certificate}, this agrees with its residual.

\begin{proposition}[Spectral leakage]\label{prop:leakage}
Let $g=a-b$ and $0<\sigma<g/2$. The Fourier energy outside the two windows $[a-\sigma,a+\sigma]$ and $[b-\sigma,b+\sigma]$ satisfies
\begin{equation}\label{eq:leakage}
 \sum_{\dist(\lambda_n,\{a,b\})\ge\sigma}w_n
 \le \frac{\Res(a,b)}{\sigma^2(g-\sigma)^2}.
\end{equation}
If $a,b$ are two actual heat eigenvalues on a known physical circle and $h_2$ is the mean plus the corresponding Fourier projection, put
\[
 \gamma=\inf_{\lambda_n\notin\{a,b\}}
             |(\lambda_n-a)(\lambda_n-b)|>0.
\]
Then
\begin{equation}\label{eq:fixed_projection}
 \norm{h-h_2}_2\le\frac{\sqrt{\Res(a,b)}}{\gamma}.
\end{equation}
For any $k$ observation times, the corresponding scalar laws have $\W_2$ distance at most $\sqrt{k\Res(a,b)}/\gamma$ for Euclidean cost, or $\sqrt{\Res(a,b)}/\gamma$ for the metric \eqref{eq:rmsmetric}.
\end{proposition}
\begin{proof}
Outside both windows, $|(x-a)(x-b)|\ge\sigma(g-\sigma)$. Apply this pointwise to the positive sum in \eqref{eq:proposed_residual}. The known-geometry gap is positive: apart from finitely many factors, $\lambda_n\to0$ and the product tends to $ab>0$. Parseval proves \eqref{eq:fixed_projection}. Couple the original and projected sensors using the same stationary Brownian motion. Each squared coordinate discrepancy has expectation $\norm{h-h_2}_2^2$; summing, or averaging, proves the transport statements.
\end{proof}
For simultaneous errors $|\widehat K_j-K_j|\le e_j$,
\begin{equation}\label{eq:residual_errors}
 \left|\widehat\Res(a,b)-\Res(a,b)\right|
 \le\sum_{j=0}^4|c_j|e_j.
\end{equation}
The coefficient sum is $[(1+a)(1+b)]^2\le16$. These bounds still hold for data-dependent proposed roots on the event where all five covariance errors are bounded. They do not require independent estimates of the roots and moments. As a one-sided model check, if every covariance error is at most $e$ and the smallest eigenvalue of the observed $3\times3$ Hankel matrix exceeds $3e$, then the exact matrix has rank three and at least three frequencies are occupied. Failure to reject is not validation of two-frequency support.

\subsection{An exact sixth-moment resonance test}\label{sec:resonance}
Two isolated heat windows need not represent frequencies in ratio $1:2$. A marginal sixth moment gives a phase-uniform test in a prescribed ratio interval. For a two-frequency centered polynomial
\[
 f(\theta)=A\cos(n\theta+u_0)+D\cos(m\theta+v_0),
 \quad A,D>0,
\]
write $u=A^2$, $v=D^2$, and
\begin{equation}\label{eq:B6J}
 \begin{aligned}
 B_6(u,v)&=\frac{5(u^3+v^3)+45(u^2v+uv^2)}{16},\\
 J(f)&=\frac53(\E f^3)^2-\E f^6+B_6(u,v).
 \end{aligned}
\end{equation}
\begin{proposition}[Resonance in a ratio window]\label{prop:resonance}
If $3/2<m/n<3$, then
\begin{equation}\label{eq:Jvalues}
 J(f)=\begin{cases}15u^2v/32,&m=2n,\\0,&m\ne2n.\end{cases}
\end{equation}
\end{proposition}
\begin{proof}
A non-balanced zero-frequency product of at most six Fourier factors requires a reduced resonance of total degree at most six. Inside the open ratio interval, the only such coprime pair is $1:2$. In its absence the third moment is zero and the sixth is $B_6$. In the resonant case, let $\phi$ be the relative phase after fixing the first harmonic. Direct frequency balance gives
\[
 \E f^3=\tfrac34A^2D\cos\phi,\qquad
 \E f^6=B_6+\tfrac{15}{32}A^4D^2\cos2\phi.
\]
The identity $2\cos^2\phi-\cos2\phi=1$ proves \eqref{eq:Jvalues}.
\end{proof}
The sixth moment detects resonance even when skew is zero. This does not say that sixth order is necessary for every possible observation protocol. Nor does a positive value of this statistic establish the circle model against arbitrary geometries.

Appendix~\ref{app:robust} combines \eqref{eq:leakage} with an a priori physical radius bound $R\le R_{\max}$, a sensor bound, and simultaneous errors on the eight quantities $\mu_h,K_0,\ldots,K_4,S,M_6$. When the isolation, positive-power, ratio-window, and strict moment-gap tests all pass, two selected \emph{physical} modes are proved to be in exact $1:2$ resonance and to give a close observable factor. The remaining sensor may have a nonzero tail. The conclusion is not that the entire sensor is an exact covering pullback, and an approximate factor does not justify using a unique maximum to infer its covering integer.

This distinction is complementary to sparse-moment recovery in transport distance. Fan and Li~\cite{fanli} give algorithms without a separation condition for that different target. Here the additional geometric margin is used to select individual integer Fourier frequencies and certify their exact resonance; it is not a general assertion that positive spectral measures cannot be approximated without separation.

\subsection{Convergent paths on diverging physical circles}
The following obstruction concerns the complete scalar path law, not merely finitely many moments.
\begin{theorem}[Phase-warped expanding circles]\label{thm:warp}
Let $\varepsilon=1/4$, $D=1/3$, and $h_0(x)=\cos x+D\sin2x$ on $C_1$. On $C_n$, for integers $n\ge2$, put
\begin{equation}\label{eq:warp_sensor}
 F_n(\theta)=n\theta+\varepsilon\sin\theta,
 \qquad h_n(\theta)=h_0(F_n(\theta)).
\end{equation}
For each fixed $T<\infty$, the stationary scalar path laws on $[0,T]$ satisfy
\begin{equation}\label{eq:warp_bound}
 \W_{2,\infty}(\Law(Y^{(n)}),\Law(Y^{(0)}))
 \le\frac53\left(\frac{2\pi\varepsilon}{n-\varepsilon}
             +\frac{2\varepsilon\sqrt T}{n}\right).
\end{equation}
Nevertheless, for all sufficiently large $n$, the squared $L^2$ distance of $h_n$ from every sensor with at most two occupied positive Fourier frequencies on its physical circle exceeds $0.007$. Also
\begin{equation}\label{eq:warp_gh}
 d_{\rm GH}(C_n,C_1)=\frac\pi2(n-1).
\end{equation}
\end{theorem}
The proof is in Appendix~\ref{app:warp}. The path estimate couples a nearly uniform warped initial angle with a uniform one and uses the same Brownian driver. The Fourier obstruction retains three nonzero limiting Fourier coefficients. Thus an observable two-mode approximation and a physical two-mode approximation are different objects. The example violates every fixed $R_{\max}$ and does not contradict the conditional result above. It also gives convergence of all bounded-time product moments, including a vanishing covariance residual and a positive limiting resonance signature, without the claimed physical sparsity.

\section{A noncap example and the cost of twisting}\label{sec:twists}
The hypotheses of Theorem~\ref{thm:sphere} do not require every excursion to be a cap. Define the flat bump
\begin{equation}\label{eq:bump}
 b(z)=\begin{cases}
 \exp\!\left(1-\dfrac1{1-(5z+2)^2}\right),&-\frac35<z<-\frac15,\\
 0,&\text{otherwise},
 \end{cases}
\end{equation}
and, in Cartesian unit-sphere coordinates, let
\begin{equation}\label{eq:noncap_sensor}
 h(x,y,z)=z+b(z)\left(\frac9{10}+\frac{x}{10}\right).
\end{equation}
This is smooth on the sphere. On the bump support, $h\le z+1<4/5$; off it, $h=z$. The north pole is therefore the unique maximum, and every top excursion with threshold $u>4/5$ is exactly $\{z>u\}$. On each latitude,
\begin{equation}\label{eq:gf}
 \begin{aligned}
 h(z,\varphi)&=g(z)+\eta(z)\cos\varphi,\\
 g(z)&=z+\tfrac9{10}b(z),\\
 \eta(z)&=\tfrac1{10}b(z)\sqrt{1-z^2}\ge0.
 \end{aligned}
\end{equation}
Thus M holds. Yet $h>1/2$ somewhere at $z=-2/5$ and near the north pole, whereas the entire latitude $z=-1/10$ has value $-1/10$. Every connecting path crosses that latitude, so $\{h>1/2\}$ is disconnected. This gives a concrete separation from an all-superlevels-are-caps hypothesis.

\IfFileExists{figures/noncap_profiles.pdf}{
\begin{figure}[t]
\centering
\includegraphics[width=\columnwidth]{figures/noncap_profiles.pdf}
\caption{Latitude envelopes $g(z)\pm \eta(z)$ of the explicit sensor \eqref{eq:noncap_sensor}. The level $1/2$ is reached in separated latitude regions; levels above $4/5$ lie entirely in the axial top region. Curves are evaluations of the defining functions, not evidence for the general theorem.}\label{fig:noncap}
\end{figure}
}{}

\subsection{What the latitude laws leave undetermined}
For a smooth angle function $\alpha(z)$, consider
\begin{equation}\label{eq:twist}
 k_\alpha(z,\varphi)=g(z)+\eta(z)\cos(\varphi-\alpha(z)).
\end{equation}
All these sensors have exactly the same latitude value laws and top caps as $h$. Therefore they have the same top-event/polynomial mixed tests at every lag: axial averaging commutes with the heat semigroup. These are genuine equalities for the complete families of such tests, not just for finitely many numerically checked powers. They are \emph{not} equalities of the full pair law.

To see what distinguishes them, define the first longitude coefficient
\begin{equation}\label{eq:a1}
 a_{1,s}(z,w)=\frac1{2\pi}\int_0^{2\pi}
                  \kappa_{z,w}(\psi)\cos\psi\dd\psi.
\end{equation}
For interior $z,w$, it is strictly positive. Indeed, $\kappa_{z,w}$ is a strictly increasing function of $\cos\psi$, so its covariance with the nonconstant random variable $\cos\psi$ is positive. Longitude integration, with the normalization in \eqref{eq:latitude}, gives
\begin{equation}\label{eq:twist_gap}
 \begin{aligned}
 \Gap&:=\Q(h)-\Q(k_\alpha)\\
 &=\frac18\int_{-1}^1\!\int_{-1}^1 \eta(z)\eta(w)a_{1,s}(z,w)\\
 &\hspace{3.4em}\cdot[1-\cos(\alpha(z)-\alpha(w))]\dd z\dd w.
 \end{aligned}
\end{equation}
It vanishes precisely when $e^{i\alpha(z)}$ is constant almost everywhere under $\eta(z)\dd z$. Thus the one heat-product observation resolves these twists up to the expected common axial rotation.

\subsection{A conditional alignment estimate}
\begin{proposition}[Stability within a known twist class]\label{prop:twist_stability}
Suppose $\eta$ is supported in a compact interval $I\subset(-1,1)$, $0\le \eta\le F$, $M=\int_I \eta(z)\dd z>0$, and $a_{1,s}(z,w)\ge a_*>0$ on $I^2$. For the sensors \eqref{eq:gf}--\eqref{eq:twist},
\begin{equation}\label{eq:twist_stability}
 \inf_{\beta\in\R}\norm{h-k_\alpha(z,\varphi+\beta)}_2^2
 \le \frac{4F}{a_*M}\,\Gap.
\end{equation}
\end{proposition}
\begin{proof}
Let $\dd\nu=\eta(z)\dd z/M$ and $m=\int e^{i\alpha}\dd\nu$. Equation~\eqref{eq:twist_gap} gives
\[
 \Gap\ge\frac{a_*M^2}{8}(1-|m|^2).
\]
Choose $\beta=\arg m$, arbitrary if $m=0$. The squared sensor distance is
\[
 \frac14\int \eta(z)^2|e^{i\alpha(z)}-e^{i\beta}|^2\dd z
 \le\frac{FM}{2}(1-|m|).
\]
Use $1-|m|\le1-|m|^2$ to obtain \eqref{eq:twist_stability}.
\end{proof}
For the explicit example, $I=[-3/5,-1/5]$, $F=1/10$, and $M\ge(2/125)e^{-1/3}$ are valid. At $R=1$ and $\tau=2$, Appendix~\ref{app:normalization} gives an analytic positive kernel margin and an exact sufficient coefficient in \eqref{eq:twist_stability} whose value is approximately $296.977$. The bound uses the absolute heat-series tail, not a presumed positive tail; the exact exponential expression, not the rounded decimal, specifies the guarantee.

This estimate assumes the exact latitude laws and the known profiles $g,\eta$. It does not propagate observational error through peak localization, pole alignment, or analytic continuation. Its constant deteriorates when the heat signal becomes weak. In particular, increasing $s$ drives the heat-product distinction toward zero while a fixed nonconstant twist retains its spatial separation. No uniform noisy marked-sphere inverse follows from this conditional bound.

\section{Discussion}\label{sec:discussion}
The common question is not simply whether a scalar Brownian signal identifies a geometry. It is which marked object is identified by a specified collection of scalar observations. On circles, positivity turns five covariances into a support certificate, harmonic phase information completes the primitive marking, and exact coverings delimit the result. On spheres, an entire pair law and strong reference structure first identify latitude value laws; strict equality in a classical rearrangement inequality then joins their orientations.

The two results cannot be combined into an unrestricted geometry theorem. The circle statistics can be matched on a product torus. The sphere theorem assumes roundness and uses a common-meridian ordering that is not a generic point-separation condition. Both require calibrated physical time: changing an unknown diffusion speed together with radius would confound the reported metric scale.

The main quantitative distinction is between approximation of the observable process and reconstruction of its physical representation. A small positive spectral residual yields leakage bounds, not exact sparsity. A radius cap permits isolated physical frequencies and a conditional resonance conclusion. Without such control, Theorem~\ref{thm:warp} shows that even full finite-horizon path laws can converge while physical radii diverge and physical two-frequency approximation fails. On the sphere, Proposition~\ref{prop:twist_stability} controls only a known phase-twist class. A noisy inverse for the full U/P/M model remains unresolved; analytic continuation is precisely where a simple uniqueness proof ceases to provide a usable stability estimate.

Other scalar-process reconstruction work uses different data. Assaad's quadratic--quartic construction~\cite{assaad} encodes heat geometry in the full law of a designed Gaussian/Wiener-chaos process with a fixed covariance kernel. Its scalar index is not the physical Brownian observation time in \eqref{eq:circle_generator}. That result is relevant context, not an identification theorem for the passive pair datum studied here. The older distributional polynomial problem of Baryshnikov and Stadje~\cite{baryshnikov} is also pertinent to marginal phase recovery; its full text was not accessible in this preparation, so no claim about exact overlap or priority is based on its abstract.

No minimality claim is made for the seven-number protocol. A finite-sample analysis would require a sampling design and simultaneous moment-error guarantees beyond the exact identification results here.

\section{Formal verification and evidential scope}\label{sec:formal}
Two separate accepted Lean histories support selected results, not one formal certificate for this paper. Within a model with a supplied real Brownian driver independent of a uniform initial angle, the circle chain proves the covariance expansion, Theorems~\ref{thm:certificate}--\ref{thm:seven}, spectral leakage, known-geometry projection, and the selected finite-observation transport bound of Proposition~\ref{prop:leakage}. Its joined law endpoint is finite-dimensional for the recovered raw primitive sensor, not a complete canonical $\OO(2)$ path-space construction.

The sphere chain proves the longitude Legendre product, factorization and latitude action of the supplied series, coordinate conversions, and high-cap injectivity conditional on explicit zero observations. It does not connect that series to physical Brownian transitions or actual scalar cap tests, calibrate radius or pole, or prove rearrangement and common-shift alignment. Lemma~\ref{lem:latitude} and Theorem~\ref{thm:sphere} therefore have analytic proofs here, not complete Lean verification. The general phase theorem, six-feature chart, robust resonance procedure, and path obstruction also retain written proofs beyond the accepted circle coverage.

The companion claim map specifies exact endpoints, assumptions, and historical build receipts. This revision rehashed the supplied sources and logs and replayed finite controls; it did not rebuild Lean. These checks neither prove the general analytic theorems nor enlarge formal coverage. Research-method and AI-contribution disclosures appear in the back matter.

\clearpage\onecolumn
\appendix
\renewcommand{\theequation}{\thesection\arabic{equation}}
\counterwithin*{equation}{section}
\section{General two-frequency phase recovery}\label{app:phase}
Suppose Theorem~\ref{thm:certificate} gives occupied frequencies $n=dr$, $m=ds$, with $1\le r<s$ coprime. The ordered factors determine the exact ratio and primitive scale:
\begin{equation}\label{eq:general_radius}
 \sqrt{\frac{\log b}{\log a}}=\frac sr,
 \qquad R_*=r\sqrt{\frac{-\tau}{2\log a}}=\frac Rd.
\end{equation}
Let $A=\sqrt{2w_a}$, $D=\sqrt{2w_b}$, $t=r+s$, and $M_t=\E(Y_0-\mu_h)^t$. Define
\begin{equation}\label{eq:balanced_general}
 B_t(A,D)=
 \begin{cases}
 2^{-t}\displaystyle\sum_{\substack{0\le j\le t\\j\ \mathrm{even}}}
 \binom tj A^jD^{t-j}\binom j{j/2}\binom{t-j}{(t-j)/2},&t\ \mathrm{even},\\[3pt]
 0,&t\ \mathrm{odd},
 \end{cases}
 \qquad c_t=2^{1-t}\binom tr A^sD^r>0.
\end{equation}
For $f(\theta)=A\cos(r\theta+u)+D\cos(s\theta+v)$, Laurent expansion gives
\begin{equation}\label{eq:general_phase_moment}
 M_t=B_t(A,D)+c_t\cos(su-rv).
\end{equation}
Indeed, a constant term requires $rk+s\ell=0$, where $k,\ell$ are the net signed counts of the two frequencies. Coprimality implies $(k,\ell)=j(s,-r)$. At total degree $r+s$, only $j=0,\pm1$ are possible. Balanced terms give $B_t$; the two remaining conjugate terms give $c_t\cos(su-rv)$.

A rotation changes $(u,v)$ by $(r\gamma,s\gamma)$, preserving $su-rv$ modulo $2\pi$. B\'ezout's identity shows that equality of this invariant is exactly equality of rotation orbits. Reflection changes its sign. Hence its cosine determines the $\OO(2)$ orbit. A canonical representative is
\begin{equation}\label{eq:general_canonical}
 h_*(\theta)=\mu_h+A\cos r\theta+D\cos(s\theta-\phi),
 \qquad \phi=\frac1r\arccos\!\left(\frac{M_t-B_t}{c_t}\right)\in[0,\pi/r].
\end{equation}
For genuine data the argument of $\arccos$ belongs to $[-1,1]$. Infeasible data are not repaired by silently clipping that argument.

More generally, expand any polynomial moment of finitely many readings into complex Fourier factors. Integration over the stationary initial angle forces total spatial frequency zero. If the total polynomial degree is less than $r+s$, the signed-count argument forces $k=\ell=0$, so the relative phase cancels. Brownian time factors change the surviving coefficients, not that cancellation condition. Equation~\eqref{eq:general_phase_moment} shows that degree $r+s$ is sufficient. This proves the exact first possible polynomial degree for phase information within this fixed two-frequency family. It is not a lower bound on the information in a complete law or a minimum sample size. This is an explicit orbit-separation calculation; the broader connection between invariant degree and orbit recovery is developed in~\cite{bandeira}, under a different noisy group-action observation model. The required order is selected after identifying the exact ratio; it is not uniformly bounded over all frequency pairs.

The covering proof in Theorem~\ref{thm:seven} applies with degree $d$ and shows that all full scalar path laws are unchanged by pullback to $C_{dR_*}$. Thus primitive scale, primitive marking, and covering degree remain separate in the general case as well.

\section{A six-feature inverse within the degree-two model}\label{app:chart}
This appendix assumes the sensor already has the physical form
\[
 h(\theta)=\mu_h+A\cos\theta+B\cos2\theta+C\sin2\theta,
 \quad A>0,\ C\ge0,\ B^2+C^2>0.
\]
It is not a replacement for support certification. Put $u=A^2$, $v=B^2+C^2$, and $q=e^{-\tau/(2R^2)}$. For centered readings, define $V=\E f^2$, $S=\E f^3$, $K=\E[f(X_0)f(X_\tau)]$, $M_4=\E f^4$, and $J_{31}=\E[f(X_0)^3f(X_\tau)]$. Frequency balance gives
\begin{equation}\label{eq:six_forward}
 \begin{gathered}
 V=\frac{u+v}{2},\qquad S=\frac{3uB}{4},\qquad K=\frac{qu+q^4v}{2},\\
 M_4=\frac38(u^2+v^2+4uv),\qquad
 J_{31}=\frac38\{qu(u+2v)+q^4v(v+2u)\}.
 \end{gathered}
\end{equation}
Consequently
\begin{equation}\label{eq:six_inverse}
 \begin{gathered}
 P=M_4-\tfrac32V^2=\tfrac34uv,
 \qquad z=\frac{2J_{31}-3VK}{P}=q+q^4,\\
 u=\frac{2(K-q^4V)}{q-q^4},\qquad v=2V-u,
 \qquad B=\frac{4S}{3u},\quad C^2=v-B^2.
 \end{gathered}
\end{equation}
The function $q\mapsto q+q^4$ is strictly increasing from $(0,1)$ onto $(0,2)$, so these formulas also cover zero skew. An arbitrary six-vector $(\mu_h,V,S,K,M_4,J_{31})$ lies in this model's image precisely when $P>0$, $0<z<2$, the recovered $u,v$ are positive, $C^2\ge0$, and the additional image equation $P=3uv/4$ holds. The image equation must not be discarded: it is the consistency condition for the supplied fourth moment. Conversely, constructing $A=\sqrt u$, $C=\sqrt{v-B^2}$ and the radius from $q$ reproduces all six features by \eqref{eq:six_forward}.

For completeness, a five-feature chart exists when $S\ne0$: with $T_{21}=\E[f(X_0)^2f(X_\tau)]$, one has $T_{21}/S=(2q+q^4)/3$, whose strictly increasing inverse gives $q$, followed by the same $u,B,C^2$ formulas. That chart divides by skew and cannot be extended through $S=0$ merely by assigning a value to the ratio. The six-feature chart avoids this particular singularity, not all conditioning losses.

\subsection{An explicit within-model error bound}
Consider two valid six-feature points, with absolute differences bounded by $e_\mu,e_V,e_S,e_K,e_4,e_{31}$. Assume both satisfy $P,P'\ge p_0>0$, $V,V'\le V_{\max}$, $|K|,|K'|\le K_{\max}$, $u,u'\ge u_0>0$, $u,u'\le U$, $|B|,|B'|\le B_{\max}$, and common bounds $q\ge q_{\min}>0$, $q-q^4\ge d_0>0$, $R\le R_{\max}$ (and likewise for primed parameters). Set
\begin{equation}\label{eq:six_budgets}
 \begin{aligned}
 e_P&=e_4+3V_{\max}e_V,&
 e_N&=2e_{31}+3(V_{\max}e_K+K_{\max}e_V),\\
 E_q&=(e_N+2e_P)/p_0,&
 E_u&=\{2e_K+2e_V+(8V_{\max}+3U)E_q\}/d_0,\\
 E_B&=4e_S/(3u_0)+(B_{\max}/u_0)E_u,&
 E_{C^2}&=2e_V+E_u+2B_{\max}E_B.
 \end{aligned}
\end{equation}
Then, in a common canonical gauge,
\begin{equation}\label{eq:six_stability}
 \begin{aligned}
 d_{\rm sen}(h,h')&\le e_\mu+\frac{E_u}{2\sqrt{u_0}}+E_B+\sqrt{E_{C^2}},\\
 |R-R'|&\le\frac{R_{\max}^3}{\tau q_{\min}}E_q,
 \end{aligned}
\end{equation}
where $d_{\rm sen}$ is the infimum of the uniform sensor difference over one common rotation/reflection. If $C,C'\ge c_*>0$, replace $\sqrt{E_{C^2}}$ by $E_{C^2}/(2c_*)$.

To check the constants, the ratio identity in \eqref{eq:six_inverse}, $0<z,z'<2$, and $(q+q^4)'\ge1$ give $|q-q'|\le E_q$. Use $|q^4-q'^4|\le4E_q$ and $|(q-q^4)-(q'-q'^4)|\le3E_q$ in the formula for $u$. Division by $u$, followed by a square difference, gives the other coefficient budgets. Finally $|\sqrt u-\sqrt{u'}|\le E_u/(2\sqrt{u_0})$, $|\sqrt x-\sqrt y|\le\sqrt{|x-y|}$ for $x,y\ge0$, and $\dd R/\dd q=R^3/(\tau q)$ prove \eqref{eq:six_stability}. No lower bound on $|S|$ has been used; positive harmonic powers and separation margins have not disappeared.

For actual stationary pair laws on $[-L,L]^2$ with $\ell^1$-cost $\W_1$ distance $\delta$, valid input budgets are
\begin{equation}\label{eq:pair_budgets}
 e_\mu\le\delta/2,\quad e_V,e_K\le2L\delta,\quad
 e_S\le9L^2\delta,\quad e_4,e_{31}\le32L^3\delta.
\end{equation}
The last two follow by symmetrizing the marginal or cubic--linear test: each coordinate derivative is at most $16L^3$ on centered readings of magnitude at most $2L$. Coupling-coordinate differences cost $16L^3\delta$, and the change of the two centers costs at most the same amount, since $2|\mu_h-\mu_{h'}|\le\delta$. The earlier budgets follow from the corresponding lower-order centered tests. Taking infima over couplings does not require an attained optimizer. Substitution gives actual-law stability \emph{within the assumed degree-two model}; it is not statistical confidence coverage or validation of that model.

\section{Conditional recovery of an approximate resonant factor}\label{app:robust}
This appendix records the deterministic error propagation used in Section~\ref{sec:quantitative}. Assume that the actual model is a stationary circle with $R\le R_{\max}$, that $|h-\mu_h|\le H$, and that the observed quantities have simultaneous errors $e_\mu,e_0,\ldots,e_4,e_S,e_6$. These are assumptions on population errors, not a sampling theorem. The selected roots and windows may depend on the same observations.

The order of the checks matters: first isolate the two windows and establish positive occupied powers (Section~\ref{app:robust}.1); then enclose the ratio and test the strict sixth-moment gap (Section~\ref{app:robust}.2); finally bound the selected factor and its output law (Section~\ref{app:robust}.3). A failed sufficient isolation or positivity test is inconclusive, whereas a negative bound on a nonnegative exact quantity contradicts the stated inputs. No unsuccessful sufficient test certifies nonresonance.

\subsection{Isolated windows and their occupied powers}
Choose $0<b<a<1$ and $0<2\sigma<a-b=:g$, with both closed windows inside $(0,1)$. Consecutive positive-frequency heat factors obey
\[
 \lambda_n-\lambda_{n+1}
 =\lambda_n\left(1-e^{-\tau(2n+1)/(2R^2)}\right).
\]
Consequently each window contains at most one actual positive Fourier frequency if
\begin{equation}\label{eq:window_isolation}
 2\sigma<\gamma_{\rm iso}:=(b-\sigma)
       \left(1-e^{-3\tau/(2R_{\max}^2)}\right).
\end{equation}
Indeed, the difference of two factors in one window is at least the displayed lower bound for consecutive factors; their window has width $2\sigma$.

Use the coefficients $c_j$ from \eqref{eq:residual_coefficients} and set
\begin{equation}\label{eq:robust_tail}
 \Res_+=\sum_{j=0}^4c_j\widehat K_j+\sum_{j=0}^4|c_j|e_j,
 \qquad K_+=\min\{H^2,\widehat K_0+e_0\},\qquad
 L_+=\min\left\{K_+,\frac{\Res_+}{\sigma^2(g-\sigma)^2}\right\},
 \qquad \rho=\sqrt{L_+}.
\end{equation}
A negative $\Res_+$ or $K_+$ contradicts the stated exact inputs and error bounds; it must not be silently clipped to zero. In the consistent case, $K_+$ bounds the total centered energy and $L_+$ bounds the energy outside the windows. Define
\begin{equation}\label{eq:robust_weights}
 \begin{aligned}
 \widehat w_a&=\frac{\widehat K_1-b\widehat K_0}{g},&
 E_a&=\frac{e_1+be_0+\sigma K_++L_+}{g},\\
 \widehat w_b&=\frac{a\widehat K_0-\widehat K_1}{g},&
 E_b&=\frac{e_1+ae_0+\sigma K_++L_+}{g}.
 \end{aligned}
\end{equation}
The total power in each window is within $E_a$ or $E_b$ of its displayed estimate. For example, $K_1-bK_0$ differs from $g$ times the first-window power by at most $\sigma K_0+L$: within either window the factor deviates from its proposed center by at most $\sigma$, and outside them $|\lambda-b|\le1$.

Intersect $[2(\widehat w_a-E_a),2(\widehat w_a+E_a)]$ and $[2(\widehat w_b-E_b),2(\widehat w_b+E_b)]$ with $[0,2K_+]$, obtaining $U=[u_-,u_+]$ and $V=[v_-,v_+]$. Require both intervals to be nonempty and $u_-,v_->0$. Together with \eqref{eq:window_isolation}, this proves that exactly one occupied physical mode lies in each window. Thus
\[
 h-\mu_h=f+r,\qquad
 f=A\cos(n\theta+u_0)+D\cos(m\theta+v_0),\qquad
 \norm r_2\le\rho,
\]
where $A^2=u\in U$, $D^2=v\in V$, and $m>n$. No other mode is declared absent.

\subsection{A strict moment gap certifies exact resonance}
Require the entire interval
\begin{equation}\label{eq:ratio_interval}
 \left[\sqrt{\frac{\log(b+\sigma)}{\log(a-\sigma)}},
       \sqrt{\frac{\log(b-\sigma)}{\log(a+\sigma)}}\right]
 \subset(3/2,3).
\end{equation}
It contains the actual ratio $m/n$. With $M=\max\{H,\sqrt{u_+}+\sqrt{v_+}\}$, both centered sensors $h-\mu_h$ and $f$ have absolute value at most $M$. Factorization of differences of powers and Cauchy--Schwarz give
\begin{equation}\label{eq:moment_tail_errors}
 |S-S_f|\le3M^2\rho,\qquad
 |M_6-M_{6,f}|\le6M^5\rho,
 \qquad |J(h-\mu_h;u,v)-J(f;u,v)|\le16M^5\rho.
\end{equation}
For the last bound, the difference of squared third moments is at most $6M^5\rho$, and its coefficient is $5/3$.

Evaluate $(5/3)S^2-M_6+B_6(u,v)$ on the observation intervals and $U\times V$, obtaining an outer interval $[J_-,J_+]$. The polynomial $B_6$ is increasing in each positive argument. The square of $[\widehat S-e_S,\widehat S+e_S]$ has lower endpoint zero when that interval contains zero. If
\begin{equation}\label{eq:robust_J_gate}
 J_- -16M^5\rho>0,
\end{equation}
then Proposition~\ref{prop:resonance} and \eqref{eq:moment_tail_errors} force $m=2n$ exactly. This is a strict moment test, not rounding a logarithmic ratio to a rational number. The interval for $J(f)$ must also intersect
$[15u_-^2v_-/32,15u_+^2v_+/32]$; failure of that consistency check is not an alternative classification.

\subsection{Factor parameters and output laws}
The lower-frequency heat factor and its primitive radius satisfy
\begin{equation}\label{eq:robust_q_radius}
 q\in[a-\sigma,a+\sigma]\cap[(b-\sigma)^{1/4},(b+\sigma)^{1/4}],
 \qquad R_* =\sqrt{\frac{-\tau}{2\log q}}=R/n.
\end{equation}
After a common rotation and possible reflection, the selected factor is
\[
 f_*(\phi)=\mu_h+A\cos\phi+B\cos2\phi+C\sin2\phi,
 \qquad A>0,\quad C\ge0,
\]
with $A^2=u$, $B^2+C^2=v$, and
\begin{equation}\label{eq:robust_phase_interval}
 \left|\widehat S-\frac34uB\right|\le e_S+3M^2\rho.
\end{equation}
Together with the mean interval these give outer bounds on all parameters, including the zero-skew case. The square root defining $C$ does not have uniform linear conditioning at $C=0$. Coupled constraints such as $B^2\le v$ must be retained; the center of an outer parameter box is only a displayed representative, not necessarily a feasible optimizer.

The possible covering integers obey $n\le\lfloor R_{\max}/R_{*,\min}\rfloor$. This does not turn the full sensor into a covering pullback: its nonzero residual may break that symmetry. In particular, a unique peak of the full sensor cannot remove $n$ by the exact covering argument.

The projection from the actual circle to $C_{R_*}$ couples the observed process to the selected factor. For any finite set of observation times, stationarity gives
\begin{equation}\label{eq:factor_W2}
 \W_{2,d_k}(\text{actual output law},\text{selected factor law})\le\rho.
\end{equation}
For a displayed factor in the same gauge, let $E_{\rm coef}$ bound the sum of the absolute errors of its mean and three coefficients, and let $e_{\rm inv}$ bound $|R_*^{-1}-\widehat R_*^{-1}|$. Its angular Lipschitz constant is at most
$\widehat L=|\widehat A|+2(|\widehat B|+|\widehat C|)$.
A common uniform initial angle and Brownian driver yield, for arbitrary finite times in $[0,T]$,
\begin{equation}\label{eq:displayed_factor_W2}
 \W_{2,d_k}(\text{actual output law},\text{displayed factor law})
 \le\rho+E_{\rm coef}+\widehat L e_{\rm inv}\sqrt T.
\end{equation}
Minkowski's inequality proves the claim: the respective RMS contributions are $\rho$, $E_{\rm coef}$, and at most $\widehat L e_{\rm inv}\sqrt T$. It is not a path-supremum estimate. Only the selected-factor geometry is bounded by
$d_{\rm GH}(C_{R_*},C_{\widehat R_*})=\pi|R_*-\widehat R_*|/2$; no corresponding conclusion holds for the original physical radius without resolving the covering integer.

The lineage supplies a numerical implementation and successful and inconclusive examples. Its arithmetic is ordinary floating point, not outward-rounded interval certification. Its very small illustrative moment budgets are not evidence of a practical sample size. These deterministic implications remain distinct from confidence statements for raw observations.

\section{Proof of the phase-warp obstruction}\label{app:warp}
Let the notation be that of Theorem~\ref{thm:warp}. We first couple the stationary initial angles. The map $F_n$ is a degree-$n$ orientation-preserving covering, since $F_n'=n+\varepsilon\cos\theta>0$. If $\Theta$ is uniform on $[0,2\pi)$ and $\Phi=F_n(\Theta)\bmod 2\pi$, its density relative to normalized angular measure is the sum of its $n$ inverse derivatives. Therefore
\begin{equation}\label{eq:warp_density}
 \frac n{n+\varepsilon}\le q_n(\phi)\le\frac n{n-\varepsilon}.
\end{equation}
Let $Q_n$ be the distribution function of $\Phi$ on $[0,2\pi)$ and set $U=2\pi Q_n(\Phi)$. Then $U$ is uniform, and the same representatives satisfy
\begin{equation}\label{eq:warp_initial}
 |U-\Phi|\le\frac{2\pi\varepsilon}{n-\varepsilon}.
\end{equation}
Take a real Brownian motion $W$ independent of $\Theta$. The two stationary scalar paths can be coupled as
\[
 h_n(\Theta+W_t/n),\qquad h_0(U+W_t).
\]
Using consistent lifts and the periodicity of $h_0$,
\[
 F_n(\Theta+W_t/n)=F_n(\Theta)+W_t
   +\varepsilon\bigl[\sin(\Theta+W_t/n)-\sin\Theta\bigr].
\]
The last term has magnitude at most $\varepsilon|W_t|/n$. Since $h_0$ has Lipschitz constant at most $1+2D=5/3$ and
$(\E\sup_{t\le T}|W_t|^2)^{1/2}\le2\sqrt T$, \eqref{eq:warp_initial} gives \eqref{eq:warp_bound}. Both paths are bounded in absolute value by $4/3$, so convergence in this coupling also implies convergence of all finite bounded-time product moments.

For the physical Fourier obstruction, use the absolutely convergent expansion
\[
 e^{ix\sin\theta}=\sum_{j\in\Z}J_j(x)e^{ij\theta},\qquad
 J_j(x)=\sum_{r=0}^\infty
       \frac{(-1)^r(x/2)^{j+2r}}{r!(j+r)!}\quad(j\ge0).
\]
The complex Fourier coefficients of $h_n$ at the three distinct positive frequencies $n,n+1,2n$ tend respectively to
\begin{equation}\label{eq:warp_coefficients}
 \tfrac12J_0(\varepsilon),\qquad
 \tfrac12J_1(\varepsilon),\qquad
 \frac D{2i}J_0(2\varepsilon).
\end{equation}
Other contributions to those coefficients have indices tending to infinity in a fixed smooth periodic function and hence tend to zero. Alternating-series bounds give
\[
 J_0(1/4)\ge1-1/64,\qquad
 J_1(1/4)\ge1/8-1/1024,\qquad
 J_0(1/2)\ge1-1/16.
\]
For a real sensor, the energy of a positive frequency is twice the squared modulus of its complex coefficient. Each of the three limiting energies in \eqref{eq:warp_coefficients} is strictly greater than $0.007$. Any sensor with at most two positive frequencies omits at least one of these three; orthogonal projection and Parseval therefore give the claimed eventual lower bound, regardless of its constant term or selected frequencies.

Finally, the angle correspondence between $C_n$ and $C_1$ has distortion $\pi(n-1)$, giving the upper bound in \eqref{eq:warp_gh}. Their diameters differ by exactly that amount, and the general diameter lower bound for Gromov--Hausdorff distance gives equality. The expanding-circle construction is a convergence example, not an equality of the scalar laws at any finite $n$.

\section{Sphere normalization and an explicit twist margin}\label{app:normalization}
We collect the normalizations used in the sphere proof and in the supplied conditional formal chain. They are also useful for checking computations against the physical Brownian convention.

\subsection{Latitude averaging and the heat series}
The spherical-harmonic addition formula gives, for $-1\le z,w\le1$,
\begin{equation}\label{eq:legendre_product}
 \frac1{2\pi}\int_0^{2\pi}
 P_\ell\!\left(zw+\sqrt{1-z^2}\sqrt{1-w^2}\cos\psi\right)\dd\psi
 =P_\ell(z)P_\ell(w).
\end{equation}
One way to see the normalization is to average a zonal degree-$\ell$ spherical harmonic over rotations about the fixed axis. The average remains an axial degree-$\ell$ eigenfunction, hence is a multiple of $P_\ell(z)$; evaluation at $z=1$ fixes the multiple as $P_\ell(w)$.

For an axial function $v$, the latitude heat operator is consequently
\begin{equation}\label{eq:latitude_operator}
 (T_sv)(z)=\frac12\int_{-1}^1
  \left[\sum_{\ell=0}^\infty(2\ell+1)e^{-s\ell(\ell+1)}
                    P_\ell(z)P_\ell(w)\right]v(w)\dd w.
\end{equation}
The factor $1/2$ is normalized area, not an optional convention. If
$v_\ell=\frac12\int_{-1}^1v(w)P_\ell(w)\dd w$, then
$T_sv=\sum_\ell(2\ell+1)e^{-s\ell(\ell+1)}v_\ell P_\ell$.
The kernel integrates to one, and the coordinate correlation is
\[
 \E[Z_0Z_\tau]=\tfrac13e^{-2s},\qquad s=\tau/(2R^2).
\]
For the shifted latitude $x=(1-z)/2$, the same normalization reads
\begin{equation}\label{eq:shifted_cap}
 \frac12\int_c^1F(z)\dd z
 =\int_0^{(1-c)/2}F(1-2x)\dd x.
\end{equation}
This change of variables is part of the local analytic join in the supplied sphere formal evidence; identifying $F$ with the actual observed Brownian heat transform remains a separate task.

For $|u|\le1$, $|P_\ell(u)|\le1$. If the series in \eqref{eq:sphere_kernel} is truncated after degree $L$, write $m=L+1$ and $r=e^{-s(2m+2)}$. Since
$(m+j)(m+j+1)-m(m+1)\ge(2m+2)j$ for integers $j\ge0$, its uniform tail is at most
\begin{equation}\label{eq:heat_tail}
 e^{-sm(m+1)}\left(\frac{2m+1}{1-r}+\frac{2r}{(1-r)^2}\right).
\end{equation}
This is a deterministic series bound, not a check of all steps of the inverse theorem.

\subsection{An explicit margin for the example}
The associated-Legendre addition formula gives
\begin{equation}\label{eq:first_fourier_series}
 a_{1,s}(z,w)=\sum_{\ell=1}^\infty
   \frac{2\ell+1}{\ell(\ell+1)}e^{-s\ell(\ell+1)}
                      P_\ell^1(z)P_\ell^1(w).
\end{equation}
The sign convention for $P_\ell^1$ does not affect the product. At $s=1$, the degree-one term is
$\frac32e^{-2}\sqrt{1-z^2}\sqrt{1-w^2}$. On
$I=[-3/5,-1/5]$ it is at least $(24/25)e^{-2}$. The normalized longitude coefficient of each $P_\ell$ has absolute value at most one, so the remaining terms are bounded by the scalar heat tail. A convenient, slightly coarser ratio gives
\begin{equation}\label{eq:a_star_explicit}
 a_*:=\frac{24}{25}e^{-2}
 -e^{-6}\left(\frac5{1-e^{-6}}+
                 \frac{2e^{-6}}{(1-e^{-6})^2}\right)>0.
\end{equation}
Thus $a_{1,1}\ge a_*$ on $I^2$. For the function $\eta$ in \eqref{eq:gf}, $F=\norm \eta_\infty\le1/10$. On $[-1/2,-3/10]$, the bump is at least $e^{-1/3}$ and $\sqrt{1-z^2}\ge4/5$, hence
\begin{equation}\label{eq:twist_mass}
 M:=\int_{-1}^1\eta(z)\dd z\ge\frac2{125}e^{-1/3}.
\end{equation}
Equations \eqref{eq:a_star_explicit}--\eqref{eq:twist_mass} make the coefficient $4F/(a_*M)$ in \eqref{eq:twist_stability} at most approximately $297$. The exact exponential expression, rather than this rounded value, defines the sufficient constant. This bound is restricted to the displayed twist family and the specified heat time; it is not a stability theorem for arbitrary competing sensors or noisy pair laws.

\section*{Research method and contributions}\label{sec:contributions}
This work was developed through the AbPh research workflow at EQP AI. Mark Gladden directed the project and publication preparation. AI language models contributed substantively to exploration, derivation and proof drafting, code, literature comparison, criticism and repair, formalization, and writing. The retained review stages, including blinded internal criticism and this independent AI scientific assessment, are not external human peer review. No independent external human mathematical review of the complete sphere proof is recorded in the supplied materials.

The present revision changes exposition, attribution, notation, and figures, without adding a scientific theorem or changing theorem hypotheses or conclusions. Its changes and verification record are supplied separately. No independently measured workflow advantage is asserted. Author-contribution wording remains subject to the author's approval before submission.

\section*{Acknowledgments and availability}
The author acknowledges the cited researchers for the methods and results used explicitly in the proofs, especially the work on scenery reconstruction, moment and phase recovery, and strict rearrangement. Citation does not imply their participation, endorsement, or review of this manuscript.

The accompanying review-and-revision package contains editable sources, regenerated figures and code, an independent AI assessment, a source/version index, a change log, and exact claim-to-evidence scope notes. The companion also retains the unchanged cumulative research archive, accepted formal evidence, and all supplied comparison full texts. Additional comparison manuscripts are saved alongside them with a source/version index and original URLs; older versions remain identified separately. A public versioned archive and a clean-machine formal rebuild remain release tasks; no public archival DOI is asserted here.

\bigskip
\bibliographystyle{unsrtnat}
\bibliography{references}
\end{document}